\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{155568}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Ayu Tukimiya},pdftitle={Sharp Mixing Times for the Diaconis--Gangolli Chain with Bounded Margins}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Var}{Var}
\newcommand{\mix}{\mathrm{mix}}
\newcommand{\rel}{\mathrm{rel}}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\title{\bfseries Sharp Mixing Times for the Diaconis--Gangolli\\ Chain with Bounded Margins}
\author{Ayu Tukimiya}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Consider nonnegative integer tables of total mass $N$ with prescribed
positive row and column sums bounded by a fixed $D$. We prove that
the lazy Diaconis--Gangolli unit exchange chain mixes in
$\Theta_D(N^3\log(N/\epsilon))$ attempts for $0<\epsilon\le 1/2$.
Its relaxation time is $\Theta_D(N^3)$. This proves the upper bound
conjectured by Diaconis and Saloff-Coste as reported by Dittmer.
A change in how we propose exchanges reduces the mixing time to
$\Theta_D(N\log(N/\epsilon))$. The proof transfers an entropy estimate
from permutations to uniform tables and controls the resulting additive
error by iterating on the unmatched parts of two measures.
A lower bound records how often initially occupied cells must decrease.
\end{abstract}

\section*{Part I. Questions, results and interpretation}
Sections 1--3 contain the statements and explain how they fit together.
All proofs are collected in Part II. The section references following
each statement link to its proof.
\section{The problem and its history}
Let $r\in\{1,\ldots,D\}^I$ and $c\in\{1,\ldots,D\}^J$ have common
sum $N$. Let $\pi$ be uniform on
\[
 \Omega=\{x\in\mathbb Z_{\ge0}^{I\times J}:x\one=r,\ x^\top\one=c\}.
\]
All cells are allowed. Rows and columns are labelled. Write
$R=\binom I2\binom J2$. A unit exchange adds one of the two matrices
\[
 \pm\begin{pmatrix}1&-1\\-1&1\end{pmatrix}
\]
to a rectangle. The lazy chain $P$ holds with probability $1/2$.
Otherwise it picks a rectangle and a sign uniformly and independently,
rejecting if a cell would become negative. We count all attempts.
Each legal directed exchange has probability $1/(4R)$.

For a kernel $K$ write $d_x(t)=\|K^t(x,\cdot)-\pi\|_{\tv}$, where
total variation is half the $\ell^1$ distance. Write $t_x(\epsilon)$
for the first time this distance is at most $\epsilon$,
$t_{\mix}=\max_x t_x$ and $t_{\rel}=1/(1-\lambda_2)$, with eigenvalues
in decreasing order. All logarithms are natural.

\paragraph{Context.}
Diaconis and Gangolli \cite[Sec.~10A]{dg} describe the unit walk.
The moves are the basic Markov basis for two-way tables
\cite{ds}. Dittmer \cite[Sec.~5.2.3, Theorem 5.2.9]{dittmer} gives
an $O(n^7\log n)$ bound for constant margins and attributes the
$O(n^3\log n)$ conjecture to Diaconis and Saloff-Coste on p.~73.
Here $n$ denotes the number of columns. Since $N/D\le I,J\le N$,
the bound below gives the conjectured order even when the margins
vary within the bound. We follow Dittmer's lazy convention.
Simper \cite[Theorem 5.4]{simper} compares relaxation times using
transpositions. Our argument controls total variation from point masses.
The rectangle heat bath can move several units
at once. Chen \cite[Sec.~7.2]{chen} compares spectral gaps for unit increments and heat bath. We work directly with unit moves.
For the separate task of generating a single exact sample, Arman,
Gao and Wormald \cite[Theorem 1]{agw} give an expected linear time
algorithm when $5D^4<N$.

\section{Main results}
\begin{theorem}\label{main}
Fix $D$. Uniformly over the margins above as $N\to\infty$, the lazy
chain satisfies
\[
 t_{\mix}(\epsilon)=\Theta_D\big(N^3\log(N/\epsilon)\big)
 \quad(0<\epsilon\le1/2),\qquad t_{\rel}=\Theta_D(N^3).
\]
For every fixed $0<\epsilon<1$ and every initial table,
$t_x(\epsilon)\ge (4R/N)(\log N-O_{D,\epsilon}(1))$.
\end{theorem}
\noindent{\small
\href{https://github.com/satoof2/sharp-mixing-diaconis-gangolli/blob/523b53058daf31f414125b65971cf461d87b329b/DG/Main.lean\#L178}{Lean 4 proof of Theorem~\ref*{main} (\texttt{DG.main})}
\quad\textbar\quad
\href{https://github.com/satoof2/sharp-mixing-diaconis-gangolli}{GitHub repository}\par}

The first estimate measures how long a single table can retain
information about its starting configuration. The relaxation time
measures the slowest spectral time scale. For a fixed tolerance the
two differ by a factor of order $\log N$. Reducing the tolerance
by a factor of $N$ still leaves the mixing time of order $N^3\log N$.
Sharpness here concerns the order of growth. The leading constant
and the existence of a cutoff remain open in this analysis.

\subsection{How much does the proposal rule cost?}
For $F\in\{4R,2R,N^2\}$ let $K_F$ give each legal directed exchange
probability $1/F$, placing the remaining probability on the current
table. Write $Q=K_{N^2}$, $K=K_F$ and
\[
 p=N^2/F,\qquad L=F/N,\qquad K=(1-p)\id+pQ.
\]
For large $N$ these are lazy reversible chains on the same connected
space (Section~\ref{setup}). They choose uniformly among the same
neighbours conditional on moving. Their clocks differ.

\begin{center}
\begin{tabular}{lcc}
\toprule
Proposal rule & $F$ & Mixing time at fixed accuracy\\
\midrule
Lazy rectangle and sign & $4R$ & $\Theta_D(N^3\log N)$\\
Rectangle and sign & $2R$ & $\Theta_D(N^3\log N)$\\
Corrected pair of slots & $N^2$ & $\Theta_D(N\log N)$\\
\bottomrule
\end{tabular}
\end{center}
There are order $N^4$ rectangles and only order $N^2$ ways to
choose two occupied cells. Choosing occupied cells first saves a
factor of order $N^2$ in attempts. The correction below compensates
for the extra ways of selecting a cell with several units.

\begin{theorem}\label{rates}
For all three choices of $F$,
\[
 t_{\mix}(\epsilon)=\Theta_D\big(L\log(N/\epsilon)\big)
 \quad(0<\epsilon\le1/2),\qquad t_{\rel}=\Theta_D(L).
\]
If $m_k=|\{(i,j):x_{ij}\ge k\}|\to\infty$ for $1\le k\le D$, then
for fixed $0<\epsilon<1$,
\begin{equation}\label{fine}
 t_x(\epsilon)\ge L\big[\log m_k+(k-1)\log\log m_k-O_{D,\epsilon}(1)\big].
\end{equation}
\end{theorem}

The extra logarithm in \eqref{fine} reflects a simple constraint.
An entry initially equal to $k$ must decrease at least $k$ times to
reach zero. For instance, with $x=D\id_n$ and $N=Dn$, the bracket is
$\log N+(D-1)\log\log N-O_{D,\epsilon}(1)$.
This is a one-sided refinement. The upper bound does not identify
the second-order term. Both theorems are proved in Section~\ref{finish}.

\paragraph{Implementing the pair sampler $Q$.}
Store the column labels in row slots. Draw two independent uniform
row slots with replacement. Hold if their rows or columns coincide.
Otherwise let $a,b$ be the two selected cell counts. With probability
$1/(2ab)$ exchange the column labels, and otherwise hold. This costs $O_D(1)$ expected
word operations per attempt after linear sparse initialization.
Section~\ref{setup} verifies the correction.

\section{What the intermediate results explain}
Write $\mu f$ for expectation under $\mu$ and use
$\Ent_\mu f=\mu(f\log f)-(\mu f)\log(\mu f)$ for $f\ge0$,
with $0\log0=0$. A density has $\pi f=1$. Define the excess mass
$T=N-|\{(i,j):x_{ij}>0\}|$ and the factorial weight
$W=\prod_{ij}x_{ij}!$. Constants below depend only on $D$ unless
specified otherwise.

\begin{lemma}[Repeated entries]\label{tail}
For each fixed $z\ge1$, $\pi(z^T)\le C_{D,z}$.
\end{lemma}
Even a table with many repeated entries has bounded row and column
degrees. Most exchanges involving a repeated entry spread its mass
to empty cells. The lemma quantifies the resulting scarcity of large
$T$ at equilibrium. It controls $W\le D^T$ in expectation although
$W$ can be exponentially large. See Section~\ref{setup}.

\begin{lemma}[Permutation entropy]\label{perm}
Let $u$ be uniform on bijections of $N$ slots. Let $S$ hold with
probability $1/2$ and otherwise swap the images of two independent
uniform positions. With $S_\sigma=S(\sigma,\cdot)$,
\[
 \Ent_u g\le 2(N-1)\E_{\sigma\sim u}\Ent_{S_\sigma}g,\qquad
 \Var_u h\le4N\langle h,(\id-S)h\rangle_u
\]
for $g\ge0$ and real $h$.
\end{lemma}
The first inequality bounds global uncertainty by the average
entropy seen in a single random swap. Slot labels make this estimate
available before we correct for unequal numbers of representations
of tables. See Section~\ref{permproof}.

\begin{lemma}[Transfer to uniform tables]\label{transfer}
There are $A,M>0$ such that for every $f\ge0$ and integer $s\ge0$,
\begin{equation}\label{decay}
 \Ent_\pi(K^sf)\le e^{-s/(AL)}\Ent_\pi f+M\pi f .
\end{equation}
\end{lemma}
Point masses have entropy at most $\log N!$. Thus $O_D(L\log N)$
attempts bring every starting density to bounded entropy.
The additive term prevents this estimate alone from giving
arbitrarily high accuracy. Section~\ref{transferproof} accounts for
the error caused by changing the slot weights.

\begin{lemma}[Contraction of the unmatched mass]\label{res}
For nonnegative functions $f,g$ of equal mass $m$, put
$\Phi(f,g)=m+\delta(\Ent_\pi f+\Ent_\pi g)$.
There are constants $\delta,c>0$ such that for $s=\lceil cL\rceil$,
the positive and negative parts $f',g'$ of $K^s(f-g)$ satisfy
$\Phi(f',g')\le(3/4)\Phi(f,g)$.
\end{lemma}
Removing common mass after each block preserves the difference
exactly. If little mass cancels, the entropy must fall. This
alternative yields the additive cost $O_D(L\log(1/\epsilon))$
after the initial approach to equilibrium. See Section~\ref{resproof}.

\clearpage
\large
\setlength{\parskip}{4pt plus 1pt minus 1pt}
\setlength{\parindent}{0pt}
\raggedbottom
\section*{Part II. Proofs}
\section{Proposal rates and repeated entries}\label{setup}
\subsection{From proposed rectangles to legal exchanges}
Write $x\sim y$ if the two tables differ by one legal unit
exchange, and let $d(x)$ count the neighbours of $x$. The entries
of our transition matrix are
\[
 K_F(x,y)=
 \begin{cases}
  1/F & x\sim y,\\
  1-d(x)/F & x=y,\\
  0 & \text{otherwise}.
 \end{cases}
\]
The four changed cells recover the rectangle and the two negative
differences recover the sign. This establishes the formula for $4R$
and $2R$, including the self-loops caused by rejected proposals.
For the pair rule one must also account for the number of ways of
selecting the same two cells.
\paragraph{The three chains.}
For sufficiently large $N$, $p\le1$ since $R=\Theta_D(N^4)$.
Each exchange is determined by its unordered pair of decreasing
positive cells. There are at most $\binom N2$ such pairs, so $Q$
and hence $K$ hold with probability at least $1/2$. Symmetry gives
reversibility. To see connectivity, assign $r_i$ distinct slots to
row $i$ and $c_j$ to column $j$. A bijection from row slots to
column slots gives the table of counts. Every table arises, and
swapping two images either preserves the table or makes a legal move.
Transpositions connect the bijections. In particular $|\Omega|\le N!$.

\paragraph{Counting slot pairs.}
For example, if the two cells to be decreased have values 2 and 3,
there are six ways of selecting one unit from each, with two orders
per selection. The acceptance coin has success probability $1/12$.
The proposal probability $12/N^2$ thus reduces to $1/N^2$.
The reverse proposal uses the two new counts and has the same
accepted probability, even when its raw probability differs.
\paragraph{Pair implementation.} For an exchange decreasing cells of sizes $a,b$, exactly
$2ab$ ordered slot pairs give the proposal. Its probability
after acceptance is $1/N^2$. Scanning the two rows suffices to find
$a,b$. With a row index per slot, sparse initialization uses $O_D(N)$
time and space and each attempt costs $O_D(1)$ expected operations
on logarithmic-size words with uniform random words.

\paragraph{Time scales.}
For any test function $h$,
\[
 (K_F-\id)h(x)=\frac1F\sum_{y\sim x}(h(y)-h(x)).
\]
This identity explains why $p=N^2/F$ is independent of the current
table. The actual probability $d(x)/F$ of leaving the table can vary.
We will use $N/p=L$ when converting estimates for $Q$ to estimates
for $K_F$.

\clearpage
\subsection{Equilibrium tails for repeated entries}
\begin{proof}[Proof of Lemma~\ref{tail}]
Let $s(x)$ be the number of positive cells and $m(x)$ the number
with value at least two. Because each positive cell contributes
at most $D$ units and each repeated cell contributes at most $D$
units of excess,
\[
 s(x)\ge N/D,\qquad T(x)=\sum_{ij}(x_{ij}-1)_+,\qquad m(x)\ge T(x)/D .
\]
For two distinct positive cells in different rows and columns,
write $a,b$ for their values and $a',b'$ for the cross values.
Counting cells lost and gained gives
\[
 \Delta T=\one_{\{a=1\}}+\one_{\{b=1\}}
           -\one_{\{a'=0\}}-\one_{\{b'=0\}} .
\]
Call a pair of positive cells exceptional if they share a row or
column or if either cross cell is positive. For a given first cell,
the second lies in a row incident to its column or a column incident
to its row, giving at most $2D^2$ choices. Thus only $O_D(N)$ pairs
can increase $T$. A nonexceptional pair decreases $T$ if at least
one member has value at least two. There are at least $T/D$ such
cells, each with at least $N/D-2D^2$ nonexceptional partners.
Dividing by two for possible double counting gives, under $Q$,
\[
 \Pr_x(\Delta T<0)\ge c_0T/N,\qquad
 \Pr_x(\Delta T>0)\le C/N,\qquad |\Delta T|\le2.
\]
For example, the downward probability is at least
$m(x)(N/D-2D^2)/(2N^2)$, which is at least $T/(4D^2N)$
for $N\ge4D^3$. These inequalities concern the auxiliary chain
$Q$, which has the same stationary law as $K$.
Let $a_j=\pi(T=j)$, zero for negative $j$. In stationarity the flow
out of $\{T\ge j\}$ from level $j$ alone is at least $c_0ja_j/N$.
The inflow is at most $C(a_{j-1}+a_{j-2})/N$. Thus
$G(z)=\sum_j a_jz^j$ satisfies $G'(z)\le C(1+z)G(z)$ for $z\ge1$.
More explicitly, for $j\ge1$ the flow inequality reads
$j a_j\le C(a_{j-1}+a_{j-2})$. Multiplying by $z^{j-1}$ and
summing produces $CG(z)$ from the first term and $CzG(z)$
from the second. Since $G$ is a finite polynomial with $G(1)=1$,
\[
 \log G(z)\le C\int_1^z(1+y)\,dy=C(z-1)+C(z^2-1)/2 .\qedhere
\]

\end{proof}

\clearpage
\section{Proof of Lemma~\ref{perm}}\label{permproof}
\subsection{Entropy under conditioning}
We first record why the two averaging operations in this proof
give inequalities in opposite directions. For $a>0$ set
$\psi_a(y)=y\log(y/a)-y+a$ on $y\ge0$. Its minimum is zero at
$y=a$. Writing $\bar g=vg$, direct expansion gives
\[
 v\psi_a(g)=\Ent_v g+\psi_a(\bar g).
\]
If $\bar g=0$, the final term tends to zero as $a$ decreases to zero.
For a probability law $v$,
\[
 \Ent_v g=\inf_{a>0}v[g\log(g/a)-g+a].
\]
Thus entropy is concave in the law, and $v\le Cw$ pointwise implies
$\Ent_v g\le C\Ent_w g$ since the integrand is nonnegative.
It is convex in the function by the log-sum inequality.

For clarity, if $g=\sum_j p_jg_j$ is a convex combination, the
log-sum inequality applied at a point $x$ reads
\[
 g(x)\log\frac{g(x)}{vg}
 \le\sum_j p_j g_j(x)\log\frac{g_j(x)}{vg_j}.
\]
Integration proves convexity. Terms of zero mass are omitted.
For a mixture of laws $v=\sum_jp_jv_j$, the infimum above instead
gives $\Ent_v g\ge\sum_jp_j\Ent_{v_j}g$.
Reveal the images of a uniform bijection in an independent uniform
order. For a fixed order, let $g_i$ be the conditional mean of $g$
after $i$ revelations. Telescope the expectations of $g_i\log g_i$
from $i=0$ to $N$. Each increment is the expected entropy of the
next conditional mean over the possible next images.

Specifically, let $\mathcal F_i$ be the information after $i$
images and put $\phi(y)=y\log y$. The identities
$g_i=\E[g\mid\mathcal F_i]$ and
$\E[g_i\mid\mathcal F_{i-1}]=g_{i-1}$ give
\[
 \Ent_u g=\sum_{i=1}^N\E\left[
  \E[\phi(g_i)\mid\mathcal F_{i-1}]-\phi(g_{i-1})\right].
\]
The bracket is an entropy on the set of remaining images.
Bounding it by an average over swaps is the only point where
the structure of the permutation space enters.

\clearpage
\subsection{A coupling of the conditional completions}
Given the past, suppose $\ell$ positions remain and position $i$
is next. Draw a uniform completion $\sigma$. To force image $b$
at $i$, swap its image with that at $\sigma^{-1}(b)$. Each forced
completion has exactly $\ell$ preimages, so averaging the resulting
value of $g$ over completions gives the conditional mean for $b$.
Indeed, given a forced completion, exchange its image at $i$ with
that at any remaining position, including $i$. These are exactly
the possible original completions. If $\mathcal B$ is the remaining
image set, let $\sigma_b$ denote the forced completion and put
$h_\sigma(b)=g(\sigma_b)$. The bracket on the preceding page is
\[
 \Ent_{\mathrm{Unif}(\mathcal B)}(\E_\sigma h_\sigma)
 \le \E_\sigma\Ent_{\mathrm{Unif}(\mathcal B)} h_\sigma .
\]
Convexity in the function bounds the increment by the average,
over completions, of the entropy over uniform $b$. For fixed
$\sigma$ this chooses the exchange partner uniformly among the
$\ell$ remaining positions, including $i$.

To check the averaging over orders, fix one order first. The
revealed prefix followed by a uniform completion has probability
$1/N!$ for each bijection. This law is the same for every order,
so conditioning on the completed $\sigma$ leaves the order uniform.
For fixed $\sigma$, concavity in the law lets us
average the order inside the entropy for an upper bound. The resulting
law holds with probability $1/\ell$ and gives each transposition
probability $(1-1/\ell)/\binom N2\le2/N^2$. It is dominated by
$2S_\sigma$, including at the centre. The last revelation contributes
zero. Summing proves the entropy bound.

For the last step in detail, the coefficient of $t^2$ in
$\Ent_v(1+th)$ is $\Var_v(h)/2$. Thus
\[
 \Var_u h\le2(N-1)\E_u\Var_{S_\sigma}h
 \le2(N-1)\sum_{\sigma,\tau}u(\sigma)S(\sigma,\tau)
                  (h(\tau)-h(\sigma))^2 .
\]
The sum is twice $\langle h,(\id-S)h\rangle_u$ by stationarity.
\hfill$\square$
\clearpage
\section{Proof of Lemma~\ref{transfer}}\label{transferproof}
\subsection{Why the factorial weight appears}
Write $X(\sigma)$ for the table of the bijection $\sigma$.
For each row $i$, partition its labelled slots into groups of
sizes $x_{i1},\ldots,x_{iJ}$ according to their destination columns.
For each column $j$, match its $c_j$ incoming slots to its labelled
positions. Thus, writing $A_*=\prod_i r_i!\prod_j c_j!$,
\[
 |X^{-1}(x)|=
 \prod_i\binom{r_i}{x_{i1},\ldots,x_{iJ}}\prod_j c_j!
 = A_*/W(x).
\]
For instance a cell of size two divides the count by two, because
interchanging the two units inside the cell does not change the
assignment of destination columns.
\paragraph{Counting representations.}
For a function of the table we use the same symbol for its lift to
bijections. Summing the preceding count, weighted by $W$, gives
$Z=uW=A_*|\Omega|/N!$.

Consequently $\nu=Wu/Z$, $Z=uW$, projects to $\pi$, with
\[
 1\le Z=1/\pi(W^{-1})\le\pi W\le C
\]
by Lemma~\ref{tail}. Write $v=S_\sigma$ at a centre projecting to
$x$. The projection of $v$ gives an exchange decreasing cells of
values $a,b$ probability $ab/N^2$. Because $a,b\le D$ and
$Q(x,x)\ge1/2$, this projected law is bounded by $C Q(x,\cdot)$.

For later use, the normalization identity follows by taking
the expectation of $1/W$ under $\nu$. This gives
$\pi(1/W)=u(1)/Z=1/Z$. Cauchy--Schwarz implies
$\pi(W)\pi(1/W)\ge1$. Finally $j!\le D^{j-1}$ for
$1\le j\le D$, which proves $W\le D^T$.

The local comparison can also be read directly from the slot counts.
Among the $N^2$ ordered pairs, $2ab$ induce the desired swap before
the independent holding coin. Thus, for every nonnegative table
function $h$,
\[
 S_\sigma(h\circ X)\le \max(D^2,2)\, Qh(X(\sigma)).
\]
This bound includes the holding atom, which matters when comparing
entropies. The weight $W$ itself has no uniform pointwise upper
bound as $N$ grows. We next use its ratios along single transitions.

\clearpage
\subsection{Separating the local entropy and the weight error}
\paragraph{Local weight changes.}
For $\pi f=1$, apply Lemma~\ref{perm} to $Wf/Z$. By homogeneity,
with $w(\tau)=W(\tau)/W(\sigma)$ on the support of $v$,
\[
 \Ent_\pi f+\pi(f\log W)-\log Z
 \le 2(N-1)\E_{\sigma\sim\nu}\Ent_v(wf).
\]
To verify the two sides, first note that $u(Wf/Z)=1$ and
\[
 u[(Wf/Z)\log(Wf/Z)]
 =\pi(f\log f)+\pi(f\log W)-\log Z.
\]
At each centre $\sigma$, factor $W(\sigma)/Z$ out of the
local entropy by homogeneity. This changes the outer law from
$u$ to $\nu$, leaving the relative weight $w$ inside.
For an exchange increasing cells of values $a',b'$, the ratio is
$(a'+1)(b'+1)/(ab)$, so $D^{-2}\le w\le D^2$. Expanding yields
\[
 \Ent_v(wf)=(vw)\Ent_{wv/(vw)}f+v[wf\log(w/(vw))].
\]
In fact if $m=v(wf)$, the first term on the right is
$v[wf\log f]-m\log(m/(vw))$. Adding the second term gives
$v[wf\log(wf)]-m\log m$, as required. If $m=0$ both sides
vanish. For any nonnegative table function $h$ the estimate
$v[wh]\le D^2 C Qh(x)$ applies in particular to $\psi_a(f)$.
Taking the infimum over $a$ proves the desired comparison for
the first term without a second normalization factor.
The first term is at most $C\Ent_{Q(x,\cdot)}f$ by the law
comparison in Section~\ref{permproof}. Put $A_\sigma=\{\tau:w(\tau)\ne1\}$.
The Lipschitz bound for the logarithm on this interval bounds
the absolute value of the second term by
\[
 C\big(v[wf\one_{A_\sigma}]+v(wf)v(A_\sigma)\big).
\]
Indeed, $|\log w|\le C\one_{A_\sigma}$, and
$|vw-1|\le v|w-1|\le C v(A_\sigma)$ gives
$|\log(vw)|\le C v(A_\sigma)$. The second estimate is needed
even on transitions where $w=1$.

\clearpage
\subsection{Averaging at the correct endpoint}
There are $O_D(N)$ exceptional pairs from Lemma~\ref{tail}, with at
most $D^2$ slot pairs each. Outside these pairs the weight changes
only if a slot in a repeated cell is touched. There are at most
$2T$ such slots. Thus $v(A_\sigma)\le C(1+T(\sigma))/N$.

In detail, a cell of size $j\ge2$ contains $j\le2(j-1)$
slots. The probability that either uniform position hits one of
these slots is at most $4T/N$. If neither is hit and both cross
cells are empty, the move replaces two ones by two ones and
$W$ is unchanged. A proposal that leaves the table fixed also
leaves $W$ unchanged.
It matters which endpoint carries $f$. Reverse the average using
\[
 \nu(\sigma)S(\sigma,\tau)w(\tau)=\nu(\tau)S(\tau,\sigma).
\]
For the first term use $\tau\in A_\sigma$ if and only if
$\sigma\in A_\tau$. For the second use
$T(\sigma)\le T(\tau)+2$. Both averaged terms are therefore at most
$C(1+\pi(fT))/N$.

Here are the two sums explicitly. Put $a(\sigma)=S_\sigma(A_\sigma)$
and write $w_{\sigma\tau}=W(\tau)/W(\sigma)$. The first sum is
\begin{align*}
 &\sum_{\sigma,\tau}\nu(\sigma)S(\sigma,\tau)w_{\sigma\tau}
          f(\tau)\one_{\{\tau\in A_\sigma\}}\\
 &\qquad=\sum_\tau\nu(\tau) f(\tau)a(\tau)
 \le (C/N)\pi[f(1+T)] .
\end{align*}
For the second sum, reversal leaves the exceptional probability
at the old centre. Thus
\begin{align*}
 &\sum_{\sigma,\tau}\nu(\sigma)S(\sigma,\tau)w_{\sigma\tau}
                  f(\tau)a(\sigma)\\
 &\qquad=\sum_\tau\nu(\tau) f(\tau)\sum_\sigma S(\tau,\sigma)a(\sigma)\\
 &\qquad\le (C/N)\sum_\tau\nu(\tau)f(\tau)(3+T(\tau)).
\end{align*}
Multiplication by the factor $2(N-1)$ in Lemma~\ref{perm}
therefore leaves an error of order $1+\pi(fT)$. These estimates
hold even if the density is concentrated on a single table.

\clearpage
\subsection{An entropy recurrence with a uniform remainder}
For any stationary transition matrix $Q$, expanding both terms
of the local entropy gives
\begin{align*}
 \sum_x\pi(x)\Ent_{Q(x,\cdot)}f
 &=\pi Q(f\log f)-\pi[(Qf)\log(Qf)]\\
 &=\pi(f\log f)-\pi[(Qf)\log(Qf)] .
\end{align*}
The mass terms in the global difference cancel since $\pi Qf=\pi f$.
Moreover $Kf=(1-p)f+pQf$ implies
\[
 \Ent_\pi(Kf)\le(1-p)\Ent_\pi f+p\Ent_\pi(Qf).
\]
Dropping $\pi(f\log W)\ge0$ and using the bound on $\log Z$
now leaves only one term involving $T$.
\paragraph{Absorbing the error.}
Stationarity gives $\E_{x\sim\pi}\Ent_{Q(x,\cdot)}f
=\Ent_\pi f-\Ent_\pi(Qf)$. By convexity the entropy drop for
$K$ is at least $p$ times that for $Q$. As $N/p=L$,
\[
 \Ent_\pi f\le CL[\Ent_\pi f-\Ent_\pi(Kf)]+C(1+\pi(fT)).
\]
Fix this constant $C$ first. Nonnegativity of relative entropy
against the law proportional to $e^{2CT}\pi$ gives
$2C\pi(fT)\le\Ent_\pi f+\log\pi(e^{2CT})$.
Lemma~\ref{tail} bounds the last logarithm uniformly. Rearranging
gives $\Ent_\pi(Kf)\le(1-1/(AL))\Ent_\pi f+M/(AL)$ for fixed
$A,M$. Iteration and rescaling by the mass give \eqref{decay}.

For clarity, before rescaling, put $H_j=\Ent_\pi(K^j f)$.
The variational estimate for $\pi(fT)$ follows by integrating the
logarithm of the density ratio $fG(e^{2C})/e^{2CT}$ against
$f\pi$. Its coefficient $2C$ is fixed independently of $G(e^{2C})$.
The resulting recursion has the explicit solution bound
\[
 H_s\le (1-\eta)^s H_0+
           M\eta\sum_{i=0}^{s-1}(1-\eta)^i
 \le e^{-\eta s}H_0+M,\qquad \eta=1/(AL).
\]
For $m=\pi f>0$ apply this to $f/m$ and multiply by $m$.
The additive term becomes $Mm$. This dependence on the mass
is essential when we remove common parts below.
\hfill$\square$
\clearpage
\section{Proof of Lemma~\ref{res}}\label{resproof}
\subsection{From a bounded density to a bounded entropy hypothesis}
For a reversible chain $H$ with stationary law $\rho$, write
\[
 \mathcal E_H(h)=\frac12\sum_{x,y}\rho(x)H(x,y)(h(x)-h(y))^2
 =\langle h,(\id-H)h\rangle_\rho.
\]
We use the slot comparison a second time, now on the squared
differences of a bounded function.
\paragraph{Bounded entropy implies overlap.}
For $0\le h\le a$ and $k\ge1$, centre at $uh$ and split the
$\nu$ integral at $W=k$. On the first part $\nu\le ku$,
and the remaining mass is at most $\pi W/k$. Thus
\[
 \Var_\pi h\le k\Var_u h+Ca^2/k
 \le CkL\langle h,(\id-K)h\rangle_\pi+Ca^2/k.
\]
Indeed, in the edge sum for $S$ we have $u\le C\nu$ and the
projected transition law is bounded by $CQ(x,\cdot)$.
Lemma~\ref{perm} and $\id-K=p(\id-Q)$ give the second inequality.

More explicitly, taking $b=uh$ and writing the lift as $h$,
\begin{align*}
 \Var_\pi h&\le \nu[(h-b)^2\one_{\{W\le k\}}]
                +\nu[(h-b)^2\one_{\{W>k\}}]\\
 &\le k\,u[(h-b)^2]+a^2\pi(W>k).
\end{align*}
The first term is at most $4kN\mathcal E_S(h)$, and
$\mathcal E_S(h)\le C\mathcal E_Q(h)=C\mathcal E_K(h)/p$.
The second is at most $a^2\pi W/k$.
Let $V_j=\Var_\pi(K^jh)$. Laziness gives spectrum in $[0,1]$,
so $\id-K^2\succeq\id-K$ as quadratic forms. Applying the
preceding estimate to $K^jh$ yields
\[
 V_j-V_{j+1}\ge (V_j-Ca^2/k)/(CkL),\qquad
 V_s\le a^2e^{-s/(CkL)}+Ca^2/k.
\]
The recurrence uses $V_j-V_{j+1}=\langle K^jh,(\id-K^2)K^jh\rangle_\pi$.
The error is the equilibrium level of this scalar recurrence.
It does not accumulate linearly in the number of steps.
For a density $f$ with $\Ent_\pi f\le U$, take $h=f\wedge a$.
Since $y\log y\ge-1/e$, the discarded mass is at most
$(U+1/e)/\log a$. Choose first $a>1$ so this is at most $1/16$,
then $k$ and $s/L$ large enough that $V_s\le1/16$. Hence
\[
 \tfrac12\pi|K^sf-1|\le\pi(f-h)+\tfrac12\sqrt{V_s}\le3/16.
\]

Here the comparison with the mean $\pi h$ costs at most
$\sqrt{V_s}/2$ by Cauchy--Schwarz. The other two terms are half
the discarded mass each, one from truncation and one from replacing
$\pi h$ by one.

\clearpage
\subsection{A contraction that survives cancellation}
Let $u_1=K^sf$, $u_2=K^sg$, and $h_*=\min(u_1,u_2)$.
The new pair $f'=u_1-h_*$ and $g'=u_2-h_*$ satisfies
\[
 f'-g'=K^s(f-g),\qquad m'=m-\pi h_*=\tfrac12\pi|u_1-u_2|.
\]
Thus the iteration loses no information about the difference that
we want to bound.
\paragraph{Cancelling common mass.}
Write $J_0=\Ent_\pi f+\Ent_\pi g$, using primes for the next pair.
For $0\le h\le u_0$,
\[
 \Ent_\pi h+\Ent_\pi(u_0-h)\le\Ent_\pi u_0+(\pi u_0)\log2 .
\]
Splitting decreases the integral of $y\log y$, and the change
in the mass term is bounded by the binary entropy bound.
Indeed if $m_*=\pi u_0>0$ and $\theta=\pi h/m_*$, the increase
in the mass term is
\[
 m_*[-\theta\log\theta-(1-\theta)\log(1-\theta)]\le m_*\log2 .
\]
The integral inequality follows from $h\le u_0$ and
$u_0-h\le u_0$ by bounding both logarithms by $\log u_0$.
Apply this to $f'\le K^sf$ and $g'\le K^sg$. For $s\ge AL\log4$,
\[
 m'\le m,\qquad J'_0\le J_0/4+Bm,\qquad B=2M+2\log2 .
\]
Take $\delta=1/[8(1+B)]$, $U=2/\delta$, then fix $s=\lceil cL\rceil$
large enough for the bounded entropy estimate with this $U$.
If $m>0$ and $J_0\le Um$, apply that estimate to
$f/m,g/m$. The triangle inequality gives $m'\le3m/8$, whence
$\Phi'\le m/2+\delta J_0/4$. If $J_0>Um$, then $m<\delta J_0/2$,
so $\Phi'\le(9/8)m+\delta J_0/4\le3\Phi/4$.
To see the constants in the second case, subtract the desired
upper bound from the estimate on $\Phi'$:
\[
 (9/8)m+\delta J_0/4-(3/4)(m+\delta J_0)
 =3m/8-\delta J_0/2<0 .
\]
There is no dependence of $B$ on the final choice of $s$. The
constants in the entropy recurrence determine $B$, then $B$ fixes
$U$, and only then is the block length chosen.
The zero mass case is immediate.

\hfill$\square$
\clearpage
\section{Proof of Theorems~\ref{main} and~\ref{rates}}\label{finish}
\subsection{Mixing and relaxation upper bounds}
We first explain how the two time scales in the mixing bound
arise. For a start at $x$ let $f_t(y)=K^t(x,y)/\pi(y)$. Detailed
balance gives
\[
 f_{t+1}(y)=\sum_z \frac{\pi(z)K(z,y)}{\pi(y)}f_t(z)
           =\sum_z K(y,z)f_t(z).
\]
In particular $f_0=\one_{\{x\}}/\pi(x)$ and
$\Ent_\pi f_0=\log(1/\pi(x))$.
By reversibility densities evolve by $K$. A point mass has entropy
$\log|\Omega|\le\log N!$. By Lemma~\ref{transfer}, after
$t_0=\lceil AL\log(N\log N)\rceil$ steps its density has entropy
at most $M+1$. Start Lemma~\ref{res} with this density and the
constant one. The signed difference evolves exactly by $K^s$ at
each iteration. Its positive mass equals the total variation distance.
Thus for every start,
\[
 d_x(t_0+js)\le [1+\delta(M+1)](3/4)^j.
\]
Indeed the pair after $j$ applications has difference
$f_{t_0+js}-1$. The common mass bounds half its absolute integral
and is bounded in turn by $\Phi$. It suffices to take
\[
 j=\left\lceil
 \frac{\log(1+\delta(M+1))+\log(1/\epsilon)}{\log(4/3)}
 \right\rceil .
\]
The initial cost $t_0$ is paid only once. Each additional block
takes $s=O_D(L)$ attempts. Hence
\[
 t_0+js\le C_D L(\log N+\log(1/\epsilon)).
\]
This gives the required mixing upper bound. For a second eigenfunction,
take its positive and negative parts as the starting pair. They have
equal mass by orthogonality to constants. Each part is multiplied
by $\lambda_2^s$ in one block since $\lambda_2\ge0$. Homogeneity
gives $\lambda_2^s\le3/4$, hence $t_{\rel}\le1+s/\log(4/3)$.

For the relaxation bound in more detail, let $\phi$ be an
eigenfunction of $\lambda_2$ with $\pi\phi=0$. Then
\[
 (K^s\phi)_+=\lambda_2^s\phi_+,\qquad
 (K^s\phi)_-=\lambda_2^s\phi_- .
\]
The functional $\Phi(\phi_+,\phi_-)$ is strictly positive.
Dividing the contraction by it gives the eigenvalue estimate.
Finally $1/(1-e^{-a})\le1+1/a$ for $a>0$, applied to
$a=\log(4/3)/s$, gives the asserted bound.

\clearpage
\subsection{The cost of high accuracy}
The upper bound combines two mechanisms. To match it from below
we first exhibit an observable that decays slowly, and then show
that many initially occupied cells take time to disappear. The
single observable already suffices for the relaxation time.
Fix a cell $e$ and put $A_e=\{x:x_e>0\}$. Matching one specified
pair of slots shows $\pi A_e>0$. Each table in $A_e$ allows at least
$N/D-2D$ exchanges decreasing $e$, by pairing it with positive cells
outside its row and column. From any resulting table the two cells
to decrease in the reverse exchange can be chosen in at most $D^2$
ways. Counting over all destinations gives $\pi A_e\le C/N$.
This count is over all exchanges that decrease $e$, even if
the resulting entry remains positive. If $e=(i,j)$ then the
reverse move must decrease a positive cell in row $i$ and one in
column $j$. Those choices determine the whole rectangle. Thus
\[
 |\Omega|\pi(A_e)(N/D-2D)\le |\Omega|D^2 .
\]
For large $N$ the event has probability strictly between zero and
one, so its indicator has positive variance.
At most $N$ partners can decrease $e$, so the exit probability is
at most $q=N/F=1/L$. The Rayleigh quotient of $\one_{A_e}$ gives
\[
 1-\lambda_2\le q/(1-C/N).
\]
In fact, for $h=\one_{A_e}$ the variational formula for the
gap gives
\[
 1-\lambda_2\le
 \frac{\mathcal E_K(h)}{\Var_\pi h}
 =\frac{\sum_{x\in A_e}\pi(x)K(x,A_e^c)}
        {\pi(A_e)(1-\pi(A_e))}
 \le\frac{q}{1-\pi(A_e)} .
\]
Reversibility cancels the factor $1/2$ in the edge formula.
This proves the relaxation lower bound. Scale the second eigenfunction
to have supremum norm one and start where the absolute maximum is
attained. Its expectation gives $2\max_x d_x(t)\ge\lambda_2^t$, so
\[
 t_{\mix}(\epsilon)\ge
 \frac{\log(1/(2\epsilon))}{-\log(1-q/(1-C/N))}.
\]

The denominator in the last bound is $q(1+O_D(1/N))$ since
$q\le1/N$. The coefficient of $\log(1/(2\epsilon))$ is therefore
at least $(1-O_D(1/N))L$. This estimate has no $\log N$ term.
For that term we need simultaneous information on several cells.

\clearpage
\subsection{Survival of initial entries}
Fix $1\le k\le D$ and let $A$ be the set of cells whose initial
value is at least $k$. These cells can share rows or columns.
At each attempt we enlarge the set of actual decreases by artificial
marks. The marks make the marginal probability exactly the same
at every time, while preserving the implication needed to detect
the initial table.
We prove \eqref{fine}. Mark each of the $m=m_k$ selected cells
whenever it decreases. Given the past, let $a_e\le q$ be its
probability of decreasing. If it does not decrease, add a mark with
probability $(q-a_e)/(1-a_e)$ using fresh independent coins.
Each count $M_e$ after $t$ attempts has law $\mathrm{Bin}(t,q)$.
If $M_e<k$ then $e$ is still positive, since one exchange can remove
only one unit.

For clarity, let $\mathcal F_{j-1}$ contain the full history
including auxiliary coins up to attempt $j-1$. If $I_{ej}$ denotes
the mark indicator, then
\[
 \Pr(I_{ej}=1\mid\mathcal F_{j-1})
 =a_e+(1-a_e)\frac{q-a_e}{1-a_e}=q.
\]
This holds even if the current cell is empty. Iterating conditional
expectations proves independence across attempts for any single
cell. For example its probability generating function is
$\E z^{M_e}=(1-q+qz)^t$. Different cells need not be independent.
Pathwise, $X_t(e)\ge x_e-M_e$ since increases only help.
Two specified cells can decrease together by at most one directed
exchange. The conditional probability of marking both is at most
$B_0=1/F+3q^2$, since each extra coin has success probability at
most $q$. Here $q=O(1/N)$ and $B_0/q=O(1/N)$. We need a relative
estimate for the probability of two low counts.

To verify this, write $d$ for the conditional probability of a
simultaneous decrease at $e,f$ and $r_i=(q-a_i)/(1-a_i)$ for
$i=e,f$. If the two cells share a row or column, $d=0$.
Otherwise only their common rectangle with one specified sign can
decrease both. The simultaneous mark probability is
\[
 d+(a_e-d)r_f+(a_f-d)r_e+
          (1-a_e-a_f+d)r_er_f
 \le 1/F+3q^2 .
\]
We used $0\le r_i\le q$. The bound is conditional on the entire
past, which will allow us to multiply bounds along a prescribed
sequence of outcomes.

\clearpage
\subsection{A relative bound for two low mark counts}
The probability that neither of two cells has accumulated $k$
marks can be very small. An additive error from all simultaneous
marks would be too large after summing over all cell pairs.
Put $v=tq\to\infty$, $v=O(\log N)$ and
$u_0=\Pr(\mathrm{Bin}(t,q)<k)$. For two cells, the conditional
probabilities of no mark, either specified single mark and a double
mark are bounded above by $1-2q+B_0,q,B_0$, respectively.
For final counts $i,j<k$ with $b$ simultaneous marks, multiply these
bounds along each possible history of mark outcomes and sum. This gives
\[
 \frac{(t)_{i+j-b}}{(i-b)!(j-b)!b!}
 q^{i+j-2b} B_0^b(1-2q+B_0)^{t-i-j+b},
\]
where $(t)_a$ is the falling factorial. We claim the probability of
two counts below $k$ is at most $(1+O_D(v/N))u_0^2$.

Here $(i-b)$ attempts mark only the first cell, $(j-b)$ mark only
the second, and $t-i-j+b$ mark neither. This explains the
multinomial coefficient even when the transition probabilities
depend on the past.

For the relative estimates, denote the displayed bound by $A_b$
and set $p_i=\Pr(\mathrm{Bin}(t,q)=i)$. Direct division gives
\[
 \frac{A_0}{p_i p_j}
 =\frac{(t)_{i+j}}{(t)_i(t)_j}
 \left(\frac{1-2q+B_0}{(1-q)^2}\right)^t
 \left(\frac{1-q}{1-2q+B_0}\right)^{i+j}.
\]
The middle factor is bounded by $\exp(Ct(B_0+q^2))$ and the
last one by $1+O_D(q)$. For $b\ge1$ the exact ratio is
\[
 \frac{A_b}{A_0}=
 \frac{(i)_b(j)_b}{b!(t-i-j+b)_b}
 \left(\frac{B_0(1-2q+B_0)}{q^2}\right)^b .
\]
Since $B_0/q=1/N+3q\le4/N$ and $tq=v$, summing the
finitely many terms adds a relative error $O_D(1/(Nv))$.
These bounds are uniform in the initial table and the selected pair.

\clearpage
\subsection{Distinguishing the two laws and completing the proof}
Let $Z$ count selected cells with fewer than $k$ marks and $Y$ the
number of selected cells currently positive. We have $Z\le Y$,
$\mu=\E Z=mu_0$, and
$\Var Z\le\mu+O_D(v/N)\mu^2$. For fixed $a>0$ take
\[
 t=\lfloor L(\log m+(k-1)\log\log m-a)\rfloor .
\]
For each fixed $i<k$, the mass function satisfies
\[
 \binom ti q^i(1-q)^{t-i}
 =\frac{v^i}{i!}\,\frac{(t)_i}{t^i}\,
   \exp\big(-v+O_D(tq^2+q)\big).
\]
Here $v\sim\log m$ and $v\to\infty$. The term $i=k-1$
dominates the sum, with the same conclusion for $k=1$ where
there is only one term.
Since $tq^2=o(1)$, the binomial lower tail is asymptotic to
$e^{-v}v^{k-1}/(k-1)!$, giving $\mu\to e^a/(k-1)!$.
The cancellation behind this limit is
\[
 m e^{-v}v^{k-1}=e^{a+O(q)}
                    \left(\frac{v}{\log m}\right)^{k-1}.
\]
Only $Y$ is observable from the final table. The auxiliary marks
are used solely to lower bound its upper tail.
Chebyshev's inequality gives $\Pr_x(Y\ge\mu/2)\ge1-4/\mu-o(1)$.
In equilibrium $\pi Y\le Cm/N\le C$, so the same event has probability
at most $2C/\mu$. Taking $a$ large enough proves \eqref{fine}.
Indeed the event $\{Y\ge\mu/2\}$ gives
\[
 \liminf_{N\to\infty}d_x(t)
 \ge 1-(4+2C)(k-1)!\,e^{-a}.
\]
Choosing $a$ so this exceeds $\epsilon$ proves the asserted
one-sided bound uniformly for $k\le D$. The initial multiplicities
affect the logarithmic correction because several decreases are
necessary before the first zero.
With $k=1$ this gives the fixed accuracy lower bound.
For $\epsilon\le1/4$ combine it with the eigenfunction bound using
$\max(a,b)\ge(a+b)/2$ and $\log(1/(2\epsilon))\ge
\frac12\log(1/\epsilon)$. For $1/4<\epsilon\le1/2$ use monotonicity.
Finally $R=\Theta_D(N^4)$ follows from the positive bounded
margins, so $L=4R/N$ has order $N^3$ for the lazy rectangle
rule. For the corrected pair rule $L=N$.

This completes both proofs. \hfill$\square$

\end{document}